\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb,mathtools}
\usepackage[margin=29mm,headheight=15pt]{geometry}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Distribution identities and arithmetic descent for Hankel quotients of shifted Euler moments},pdfauthor={Sultan Zhanakhmetov}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\C}{\mathbb C}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathcal F}
\newcommand{\E}{\mathcal E}
\newcommand{\dd}{\delta_0}
\newcommand{\sech}{\operatorname{sech}}
\title[Distribution identities and arithmetic descent]{Distribution identities and arithmetic descent for Hankel quotients of shifted Euler moments}
\author{Sultan Zhanakhmetov}
\date{December 26, 2026}
\subjclass[2020]{Primary 11B68, 11B37. Secondary 15B05, 33C45}
\keywords{Euler polynomials, Bernoulli polynomials, distribution identities, Mahler equations, Hankel determinants, P-recursive sequences}
\begin{document}
\begin{abstract}
We classify normalized polynomial functionals satisfying distribution identities at two multiplicatively independent integer scales, with one integral node per residue class and nonzero rational weights. The nodes and weights are unknown. The nodes must form arithmetic progressions with constant or alternating weights, giving shifted and dilated Bernoulli or Euler functionals. The proof combines the two-base Mahler theorem with a coefficient argument. We then prove a local congruence for Hankel determinants of binomially weighted moments, allowing nonsymmetric functionals and a point mass. For the shifted Euler functional with rational shift of absolute value less than one half, the level-three Hankel quotients admit no P-recursive completion on any infinite arithmetic progression. The proof iterates a rational transformation of the mass. At level one the same obstruction holds for all real shifts in this open interval, whereas the two endpoints give quadratic formulas on each parity class.
\end{abstract}
\maketitle
\section{Introduction}
A distribution identity expresses the value of a linear functional on a polynomial as a weighted sum of its values on translated dilates. Two questions motivate this paper. How much freedom is left if the translations and weights are unknown? When can such an identity rule out linear recurrences for quotients of Hankel determinants?

Let $\F:\Q[x]\to\Q$ be linear with $\F(1)=1$. Write $F(t)=\F(e^{tx})$, interpreting the exponential coefficientwise. For an integer $m\ge2$ we consider
\begin{equation}\label{dist}
 \F(f)=\sum_{b\in I_m}\eta_{m,b}\F_y(f(b+my))\qquad(f\in\Q[x]),
\end{equation}
where $I_m\subset\Z$ is a complete system of representatives modulo $m$ and every $\eta_{m,b}\in\Q^\times$. The subscript on a functional indicates its variable. No common choice of representatives or weights is assumed across scales.

\begin{thm}\label{class}
Suppose \eqref{dist} holds at two multiplicatively independent scales. There are $D\in\Z_{>0}$ and $\gamma\in\Q$ such that
\begin{equation}\label{both}
 F(t)=e^{\gamma t}\frac{Dt}{e^{Dt}-1}
 \quad\text{or}\quad
 F(t)=e^{\gamma t}\frac{2}{1+e^{Dt}}.
\end{equation}
At every scale $m$ satisfying \eqref{dist}, the nodes in increasing order are $(1-m)\gamma+Di$, $0\le i<m$, with $(1-m)\gamma\in\Z$ and $\gcd(D,m)=1$. In the first case the weights are $1/m$. In the second case $m$ is odd and the weights are $(-1)^i$. Conversely these data give the identities.
\end{thm}

For a functional $V$ set
\[
 D_j(V)=\det(V(x^{i+l}))_{0\le i,l<j},\qquad D_0(V)=1,\qquad
 a_j(V)=-\frac{D_{j+1}(V)D_{j-1}(V)}{D_j(V)^2}.
\]
The quotient is defined for $j\ge1$ with $D_j(V)\ne0$. When the orthogonal polynomials exist, it is the negative of the lower coefficient in their monic recurrence. For a nonsymmetric functional the diagonal coefficient is separate. Define
\begin{equation}\label{levels}
 T_s(f)=\F(f^{(s)}/s!),\qquad L_s(f)=T_s(x^sf),\qquad
 L_s(x^j)=\binom{s+j}{s}\F(x^j).
\end{equation}
For the application write $L_{s,\alpha}$ when $\F=\E_\alpha$ with
\[
 \E_\alpha(e^{tx})=e^{\alpha t}\sech(t/2).
\]
For real $\alpha$ the functional is extended over $\mathbb R$. This parameter is centered, so that $D=1$ and $\gamma=\alpha+1/2$ in the Euler case of \eqref{both}.

A complex sequence $u_j$ is P-recursive if $\sum_{i=0}^m p_i(j)u_{j+i}=0$ for all sufficiently large $j$, with $p_i\in\C[j]$ not all zero. On a progression $Hj+b$ with $H>0$, a completion agrees with $a_{Hj+b}$ at every sufficiently large index where the latter is defined.

\begin{thm}\label{main}
On every infinite arithmetic progression the following statements hold.
\begin{enumerate}
\item For real $|\alpha|<1/2$, all leading determinants of $L_{1,\alpha}$ are nonzero and the quotients are not P-recursive. At $\alpha=\pm1/2$ they satisfy $a_{2n-1}=a_{2n}=n^2$ for $n\ge1$.
\item For rational $|\alpha|<1/2$, the quotients of $L_{3,\alpha}$ admit no P-recursive completion.
\end{enumerate}
\end{thm}
The second assertion allows missing indices. It makes no claim about nonvanishing of all leading determinants at level three or about the endpoints at that level.

\subsection{Relation to earlier work}
For the Appell polynomials $A_j(u)=\F((u+x)^j)$, identity \eqref{dist} reads
\[
 A_j(mu)=m^j\sum_{b\in I_m}\eta_{m,b} A_j(u+b/m).
\]
Nielsen's characterization, as reported by Carlitz \cite[pp.~309--310]{Carlitz}, starts with the classical multiplication law, including its translations and weights. For that fixed law even one admissible scale determines the monic polynomial. Carlitz also studied characterizations using more general specified relations at several scales. Farhi \cite{Farhi} studies solutions of the prescribed Raabe functional equation in several function classes. Here we require an entire moment sequence and ask which translation sets and coefficient lists are possible. The restriction to exactly one nonzero term per residue class is essential to our argument. We do not classify arbitrary distribution relations.

The compatibility equation for the corresponding Laurent polynomials belongs to the framework of multiplication of quantum integers studied by Nathanson \cite{Nath}. We use the two-base rationality theorem of Adamczewski and Bell \cite{AB}, also proved by Sch\"afke and Singer \cite{SS}. Section~\ref{masks} explains how the residue condition restricts the resulting rational function.

Earlier work of the author used Hankel congruences for Euler's constant \cite{Gamma} and formal deformations for the polygamma family \cite{Poly}. For centered Euler moments, \cite{Euler} treats every positive level. Its local block argument and its level-one polynomial basis are the starting points here. We retain the nonsymmetric first-order terms, allow a general unit weight at zero, and use an orbit of distinct masses to transfer an identity even when intermediate determinants vanish. We give a direct projective argument for level one, so that the proof does not require a separate theorem about spectral modifications. The case $\alpha=0$ in Theorem~\ref{main} is included for comparison.

\section{Recovering the translations and weights}\label{masks}
\begin{proof}[Proof of Theorem~\ref{class}]
For each admissible $m$ let $A_m(X)=\sum_b\eta_{m,b}X^b$. Then $F(t)=A_m(e^t)F(mt)$ and $A_m(1)=1$. Computing $F(t)/F(mnt)$ in two orders gives
\begin{equation}\label{comm}
 A_m(X)A_n(X^m)=A_n(X)A_m(X^n).
\end{equation}
Indeed substitution $X=e^t$ is injective on Laurent polynomials by linear independence of distinct exponentials. Write
\[
 A_m(X)=a_m X^{b_m}P_m(X),\qquad b_m=\min I_m,\quad P_m(0)=1.
\]
Comparison of the least exponents in \eqref{comm} gives $b_m=(1-m)\gamma$ with a common rational $\gamma$. The $P_m$ obey the same compatibility equation. Their exponents still represent every class once.

\smallskip\noindent\textit{A common series.}
Fix one admissible scale $m$. The series
\[
 C(X)=\prod_{j\ge0}P_m(X^{m^j})\in1+X\Q[[X]]
\]
is well defined and is the unique normalized solution of $C(X)=P_m(X)C(X^m)$, by iteration. For every other admissible $n$, the series $P_n(X)C(X^n)$ satisfies this same equation by \eqref{comm}. Thus $C(X)=P_n(X)C(X^n)$ as well. The two independent scales give two first-order Mahler equations, so $C$ is rational by \cite{AB,SS}.

\smallskip\noindent\textit{Periodicity from the zero class.}
Write $C=\sum_{i\ge0}c_iX^i$. Since the only term of $P_m$ in class zero is its constant term, $c_{mi}=c_i$ for all $i$. The finite poles of $C$ are nonzero, and a pole $w$ forces $w^m$ to be a pole by the functional equation. Thus the finite pole set consists of roots of unity. Partial fractions show that for some positive integer $T$ and all sufficiently large $i$, $c_i$ is a polynomial in $i$ on each class modulo $T$.

Choose an infinite sequence of exponents $l$ with $m^l$ constant modulo $T$. For each $i>0$ the identity $c_{m^li}=c_i$ forces the corresponding polynomial to be constant. In particular $c_i$ depends only on $i\bmod T$ for $i>0$. To include $i=0$, note that $C$ is proper. Indeed comparing degrees at infinity in $C(X)/C(X^m)=P_m(X)$ gives $(1-m)\deg_\infty C=\deg P_m>0$, where $\deg_\infty$ denotes numerator degree minus denominator degree. Thus the partial-fraction formulas hold from index zero. On each residue class their polynomial agrees with a constant at infinitely many indices and hence identically. This gives periodicity from zero.

\smallskip\noindent\textit{The first nonzero coefficient.}
Let $D$ be the least positive index with $c_D\ne0$, which exists since $c_T=c_0=1$. Choose $M=m^l>D$. The iterated mask $P_M=\prod_{i=0}^{l-1}P_m(X^{m^i})$ has exactly one exponent per residue class modulo $M$. Indeed successive reduction modulo $m$ determines each digit uniquely, starting with the least significant one. As $D<M$, the class of $D$ contains the term $c_DX^D$ of $P_M$. Consequently
\[
 c_{Mj+D}=c_Dc_j,\qquad c_{Mj}=c_j\quad(j\ge0).
\]
Take $T$ now to be the least period. It is coprime to $m$, since otherwise $T/\gcd(T,m)$ would be a period by $c_{mj}=c_j$. Multiplication by $M$ permutes the classes modulo $T$. Thus $c_{i+D}=c_Dc_i$ for every $i\ge0$. Minimality of $D$ yields
\[
 C(X)=\frac{1}{1-\epsilon X^D},\qquad \epsilon=c_D.
\]
Periodicity makes $\epsilon$ a rational root of unity, hence $\epsilon=\pm1$.

\smallskip\noindent\textit{Normalization.}
For every admissible $n$ we obtain
\[
 P_n(X)=\frac{1-\epsilon X^{Dn}}{1-\epsilon X^D}.
\]
Polynomiality forces $n$ odd when $\epsilon=-1$. The residue condition gives $\gcd(D,n)=1$, and $A_n(1)=1$ gives precisely the stated weights. The corresponding series in \eqref{both} satisfy the required equation by geometric summation. Uniqueness follows because the ratio of two normalized solutions satisfies $R(t)=R(nt)$ and has constant term one. This proves both directions.
\end{proof}

\begin{cor}
If \eqref{dist} holds at infinitely many primes with all weights units at their respective primes, only the Euler alternative is possible.
\end{cor}
\begin{proof}
Any two distinct primes are multiplicatively independent. The Bernoulli weights $1/p$ fail the unit condition at $p$.
\end{proof}
\section{An arithmetic ladder of Hankel determinants}\label{local}
Theorem~\ref{lad} extends the arithmetic ladder of \cite[Section~1]{Euler} to the local hypotheses below. The ladder is a congruence for determinants. Arithmetic descent is the resulting reduction from level $s$ to level zero or one.
Fix an odd prime $p$ and put $R=\Z_{(p)}$. Suppose that $\F(R[x])\subset R$ and that \eqref{dist} holds at $p$ with $0\in I=I_p$ and all $\eta_b=\eta_{p,b}$ in $R^\times$. Set $\chi=\eta_0$. The following statement uses only this one prime. Write
\[
 s=2d+e\ge1,\quad e\in\{0,1\},\quad k\ge1,\quad
 q=s+k,\quad r=q-d,\quad N=qp-d.
\]
Use \eqref{levels} and set
\[
 T=T_s,\qquad L=L_s+\lambda\dd,\qquad
 M=L_s+(\lambda/\chi)\dd,\qquad \lambda\in R,
\]
where $\dd(f)=f(0)$. Suppose $D_q(T),D_r(M)\in R^\times$. Let $Q,P$ be the monic polynomials of degrees $q,r$ orthogonal to lower degrees for $T,M$, respectively. They exist over $R$ by the unit assumptions. When $e=1$ require in addition
\begin{equation}\label{isotropic}
 T(Q^2)=0.
\end{equation}
Define
\[
 K=T(y^e Q^2),\qquad U=M(P^2),\qquad
 V=K L_e+\chi(U-K)\dd.
\]
\begin{thm}[Arithmetic ladder]\label{lad}
We have $D_N(L)\ne0$. For every $j\ge0$ the following left side belongs to $R$ and satisfies
\begin{equation}\label{ladcon}
 \frac{D_{N+j}(L)}{D_N(L)p^{2rj}}\equiv D_j(V)\pmod p .
\end{equation}
If $j\ge1$ and $D_j(V)\in R^\times$, then $a_{N+j}(L)$ is defined, belongs to $R$ and is congruent to $a_j(V)$ modulo $p$.
\end{thm}
When $K$ is a unit, one may replace $V$ in the quotient conclusion by $L_e+\theta\dd$ with $\theta=\chi(U/K-1)$. The scalar $K$ cancels. The index $k$ can vary, provided the local hypotheses are verified at the chosen step.

\subsection{Local coordinates}
Apply \eqref{dist} to $(x^sf)^{(s)}/s!$. The chain rule gives
\begin{equation}\label{sum}
 L(f)=\sum_{b\ne0}\eta_b p^{-s}T_y((b+py)^sf(b+py))+\chi M_y(f(py)).
\end{equation}
At zero the power $p^s$ cancels, explaining the factor $1/\chi$ in $M$. The divided derivative preserves integrality in all degrees because its monomial coefficients are binomial coefficients.

Put $J(x)=\prod_{b\in I}(x-b)$, $W=J^q/x^d$, $m_0=r$, $m_b=q$ for $b\ne0$. Then $W$ is monic of degree $N$. For a polynomial $G=W R_G$, with $R_G$ allowed to be rational, set
\[
 \Phi_b(G)=y^{m_b}R_G(b+py)
 \left(\frac{J(b+py)}{pyJ'(b)}\right)^q,\qquad
 \omega_b=\eta_b J'(b)^{2q}.
\]
These expressions equal $(b+py)^dG(b+py)/(p^qJ'(b)^q)$ off zero and $G(py)/(p^rJ'(0)^q)$ at zero. Consequently the form $\mathcal B(G,H)=p^{e-2r}L(GH)$ satisfies
\begin{equation}\label{localform}
 \mathcal B(G,H)=\sum_{b\ne0}\omega_b T((b+py)^e\Phi_b(G)\Phi_b(H))
 +p^e\omega_0 M(\Phi_0(G)\Phi_0(H)).
\end{equation}
Here $s-2d=e$ and $e-2r-s+2q=0$. Since $J\equiv x^p-x\pmod p$, we have $J'(b)\equiv-1$ and $J''(b)/2\equiv0$. Thus $\omega_b\equiv\eta_b$ and the power in parentheses in $\Phi_b$ is $1+O(p^2)$. All order symbols refer to coefficientwise membership in the indicated power of $pR$.

\subsection{Choice of columns}
For $c\in I$ and $1\le a\le m_c$ take the $N$ polynomials
\[
 E_{c,a}=W(x)\frac{p^a}{(x-c)^a}.
\]
They form a basis over $\Q$ below degree $N$ by uniqueness of partial fractions. We have
\begin{equation}\label{lower}
 \Phi_b(E_{c,a})=
 \begin{cases}
 y^{m_b-a}+O(p^2),& b=c,\\
 p^a(b-c)^{-a}y^{m_b}+O(p^{a+1}),& b\ne c.
 \end{cases}
\end{equation}
Indeed $b-c$ in the second line is a unit, and the apparent denominators cancel in the polynomial expression for $\Phi_b$.

Write $Q_0=P$ and $Q_c=Q$ off zero. For $f\in R[x]$ put
\[
 G_f=Wf+\sum_{c,a}f(c)[y^{m_c-a}]Q_c\,E_{c,a},\qquad
 \ell_b(f)=\sum_{c\ne b}\frac{f(c)[y^{m_c-1}]Q_c}{b-c}.
\]
Expanding $f(b+py)$ and using \eqref{lower} gives
\begin{equation}\label{upper}
 \Phi_b(G_f)=f(b)Q_b+p f'(b)y^{m_b+1}
                 +p\ell_b(f)y^{m_b}+O(p^2).
\end{equation}
Only the terms with $a=1$ from other nodes contribute to $\ell_b$. Their coefficients need not vanish without symmetry. Each $G_{x^i}$ is monic of degree $N+i$.

For odd $s$, orthogonality and \eqref{isotropic} imply
\begin{equation}\label{van}
 T(y^qQ)=T(Q^2)=0,\qquad T(y^{q+1}Q)=T(yQ^2)=K.
\end{equation}
Indeed $y^q-Q$ has degree less than $q$, and $y(y^q-Q)$ has degree at most $q$. The first equality extends the orthogonality through degree $q$, giving the second equality.

\subsection{Mixed blocks and the two Schur complements}
In the order of nonzero nodes, zero node, then $G_1,\ldots,G_{x^{j-1}}$, write the Gram matrix of \eqref{localform} as
\[
 \begin{pmatrix}
 A&B&X\\ B^{\mathsf T}&C&Y\\ X^{\mathsf T}&Y^{\mathsf T}&Z
 \end{pmatrix}.
\]
Modulo $p$, $A$ is a direct sum of the size-$q$ moment matrices for $T$, each in reverse order and multiplied by the unit $\eta_b b^e$. Hence $A^{-1}=O(1)$. In every term of $B$ at least one column is evaluated away from its own node, so $B=O(p)$. For $C$ both columns are off their node at every nonzero node. At zero use the first line of \eqref{lower}. This gives
\[
 C=p^e C_0+O(p^2),\qquad C_0=\omega_0(M(y^{2r-a-a'}))_{1\le a,a'\le r}.
\]
Thus $C_0$ is invertible over $R$ and
\[
 S=C-B^{\mathsf T}A^{-1}B=p^e(C_0+O(p^{2-e})),\qquad S^{-1}=O(p^{-e}).
\]
The lower-degree Gram block is nonsingular over $\Q$, proving $D_N(L)\ne0$. In the odd case its inverse need not be integral.

For $X$ the own-node term of order zero contains $T(y^{q-a}Q)=0$. All other terms are $O(p)$ by \eqref{lower}. For $Y$ the zero-node contribution is $O(p^{e+1})$ because $M(y^{r-a}P)=0$. At a nonzero node the contribution for $a\ge2$ is $O(p^2)$. For $a=1$ it is
\[
 p\omega_b b^{e-1}f(b)T(y^qQ)+O(p^2).
\]
When $e=1$ this leading term vanishes separately at each node by \eqref{van}. Therefore
\begin{equation}\label{mixed}
 X=O(p),\qquad Y=O(p^{1+e}).
\end{equation}
Eliminating $A$ and then $S$ leaves
\[
 Z_{\rm eff}=Z-X^{\mathsf T}A^{-1}X
 -(Y-B^{\mathsf T}A^{-1}X)^{\mathsf T}S^{-1}(Y-B^{\mathsf T}A^{-1}X).
\]
The first correction is $O(p^2)$. Since $B^{\mathsf T}A^{-1}X=O(p^2)$ the second is $O(p^{2+e})$. Thus $Z_{\rm eff}=Z+O(p^2)$ in either parity.

\subsection{Identification of the remaining functional}
Set $h=fg$. At $b\ne0$ and $e=0$ the term of $Z(f,g)=\mathcal B(G_f,G_g)$ is $\eta_b K h(b)$ modulo $p$. For $e=1$ its constant part vanishes by \eqref{isotropic}. In the terms of order one both occurrences of $\ell_b$ in \eqref{upper} multiply $T(y^qQ)=0$. The contribution modulo $p^2$ is therefore
\[
 p\eta_b\{h(b)T(yQ^2)+b h'(b)T(y^{q+1}Q)\}
 =p\eta_b K(xh)'(b).
\]
The zero node contributes $p^e\chi U h(0)$ modulo $p^{e+1}$. Reducing \eqref{dist} for $h$ or $(xh)'$ gives
\[
 p^{-e} Z_{\rm eff}(f,g)\equiv K L_e(h)+\chi(U-K)h(0)=V(h)\pmod p.
\]
In the ratio of the full determinant to its lower-degree principal determinant, the squared determinant of the lower basis change cancels. The remaining columns are monic of consecutive degrees. Scaling the form gives exactly
\[
 p^{(e-2r)j}D_{N+j}(L)/D_N(L)=\det Z_{\rm eff}.
\]
Dividing by $p^{ej}$ proves \eqref{ladcon}. Use the identity at $j-1,j,j+1$ to obtain the quotient assertion. Only the middle reduced determinant must be a unit. This proves Theorem~\ref{lad}.

\section{Transfer along a progression}\label{transfer}
Fix a step $H\ge1$ and a class $b\bmod H$. A row at index $n$ is complete if $D_{n+iH}(L)\ne0$ for every $0\le i\le m$. A P-recursive completion implies a relation
\begin{equation}\label{row}
 \sum_{i=0}^m P_i(n)a_{n+iH}(L)=0
\end{equation}
on all sufficiently large complete rows in that class. The coefficients can be taken in $\Q[n]$ when $L$ is rational. Indeed, after changing the progression variable to $(n-b)/H$, fix a degree bound and view the relations as rational linear equations in finitely many unknowns. A finite subset of actual rows spans the row space, so a nontrivial complex kernel implies a nontrivial rational one.

\begin{lem}\label{push}
Suppose Theorem~\ref{lad} applies at infinitely many primes with fixed $\F,s,k,\lambda,\chi$ and $K\ne0$. Restrict to an infinite subclass $p\equiv u\pmod H$. Put $V_*=L_e+\chi(U/K-1)\dd$. Then \eqref{row} implies
\[
 \sum_{i=0}^m P_i(j-d)a_{j+iH}(V_*)=0
\]
for every positive $j\equiv b-qu+d\pmod H$ with a complete row for $V_*$.
\end{lem}
\begin{proof}
Fix $j$ and its row first. Exclude the finitely many primes at which $K$ or any middle determinant $D_{j+iH}(V_*)$ fails to be a unit or a coefficient has a pole. At $n=qp-d+j$ Theorem~\ref{lad} gives a complete row in the original class beyond the threshold for all remaining sufficiently large primes. Reduce \eqref{row} modulo each such prime. The proposed equality has a fixed rational left side vanishing modulo infinitely many primes, hence holds exactly.
\end{proof}
The conclusion itself holds on complete rows. It can be used as input to another application without constructing any completion at the intermediate stage.
\section{The first shifted Euler level}\label{first}
We prove part (1) of Theorem~\ref{main}. Write $z=x-\alpha$ and work in this translated coordinate, which preserves each leading determinant by a unitriangular change of basis. Define $T(f)=\E_0(f')$ on polynomials in $z$. Then $L_{1,\alpha}$ acts on translated polynomials as $T((z+\alpha)f)$. The functional $T$ vanishes on even polynomials.

\subsection{Quadratic decomposition and determinants}
Put $\mathcal M(g)=T(zg(z^2))$. We recall the centered construction of \cite[Section 8]{Euler}. Define
\[
 F_j(y)=\prod_{i=1}^j(y-(i-1/2)^2),\qquad G_j(z)=(z-j-1/2)F_j(z^2).
\]
Factoring gives $G_j(z+1)+G_j(z)=2zF_j(z^2)$. Differentiating and using $\E_0(h(z+1)+h(z))=2h(1/2)$ gives $\mathcal M(F_j)=G_j'(1/2)=(-1)^j(j!)^2$. The monic polynomials
\[
 q_n(y)=\sum_{j=0}^n\binom nj(n!/j!)^2F_j(y),\qquad q_{-1}=0
\]
therefore have $\mathcal M(q_n)=0$ for $n>0$. Substitution of $yF_j=F_{j+1}+(j+1/2)^2F_j$ yields
\begin{equation}\label{q}
 q_{n+1}=(y+2n^2+2n+3/4)q_n-n^4q_{n-1}.
\end{equation}
For $j\le n$ the coefficient identity after division by $\binom nj(n!/j!)^2$ is
\[
 (n+1)^3/(n+1-j)=j^3/(n+1-j)+j^2+j+1+2n(n+1)-n(n-j).
\]
Repeated multiplication by $y$ gives $\mathcal M(y^i q_n)=0$ for $i<n$ and $\mathcal M(q_n^2)=(n!)^4$.

Ordering powers by parity in $D_{2n}(T)$ gives two zero diagonal blocks and two identical off-diagonal blocks for $\mathcal M$. Thus
\[
 D_{2n}(T)=(-1)^n\left(\prod_{j<n}(j!)^4\right)^2.
\]
The polynomial $q_n(z^2)$ is monic orthogonal for $T$ through degree $2n-1$ by parity and the preceding moment identities. For $D_j=D_j(L_{1,\alpha})$ it follows that
\begin{equation}\label{Dpair}
 D_{2n}=q_n(\alpha^2)D_{2n}(T),\qquad D_{2n+1}=(n!)^4D_{2n}.
\end{equation}
For the first identity evaluate the monic determinant formula at $z=-\alpha$, subtracting $-\alpha$ times the preceding column from each column in descending order. For the second, $q_n(z^2)$ remains orthogonal to degrees below $2n$ after multiplication of $T$ by $z+\alpha$, since $T(z^{2n}q_n(z^2))=0$. Its new norm is $(n!)^4$. Replacing the last monomial in the Gram basis proves the assertion.

Set $J_n=q_n(\alpha^2)/(n!)^2$, $c=3/4+\alpha^2$. Then $J_0=1$, $J_1=c$ and
\begin{equation}\label{ric}
 (n+1)^2 J_{n+1}=(2n^2+2n+c)J_n-n^2J_{n-1}.
\end{equation}
All $J_n$ are positive for $3/4\le c\le1$. In fact, at $c=1$ the sequence is constant. Otherwise put $R_n=J_n/J_{n-1}$. Induction gives $(2n+1)/(2n+2)\le R_n<1$ for $n\ge1$, since $R_1=c$ and
\[
 1-R_{n+1}=\frac{1-c+n^2(1/R_n-1)}{(n+1)^2},\quad
 \frac{(n+1)^2}{2n+4}-\frac14-\frac{n^2}{2n+1}
 =\frac{3n}{4(n+2)(2n+1)}.
\]
Equation~\eqref{Dpair} now gives
\begin{equation}\label{observ}
 a_{2n-1}=n^2R_n,\qquad a_{2n}=n^2/R_n .
\end{equation}
This proves the endpoint formulas.

\subsection{Excluding algebraic branches}
Assume $3/4\le c<1$ and set
\[
 \Phi_n(X)=\frac{2n^2+2n+c-n^2/X}{(n+1)^2}.
\]
The argument here is a special case of the projective approach in \cite{CU}. We supply it for this recurrence, including the treatment of arbitrary progression steps.

First there is no rational branch $R(n+1)=\Phi_n(R(n))$. Neither zero nor infinity is fixed. Write $R=P/Q$ in lowest terms. Clearing denominators and using coprimality gives
\[
 P(n)\mid n^2Q(n+1),\qquad Q(n+1)\mid(n+1)^2P(n).
\]
Thus $P(n)/Q(n+1)=C n^i/(n+1)^j$ with $0\le i,j\le2$. The limit of a rational branch in $\mathbb P^1$ is fixed by $X\mapsto 2-1/X$, hence is one. Therefore $i=j$, $C=1$, and
\[
 R(n)=1+k/n+l/n^2+O(n^{-3}),\qquad k=\deg Q-i\in\Z.
\]
Constant terms in $(n+1)^2R(n+1)=2n^2+2n+c-n^2/R(n)$ give $1+k+l=c-k^2+l$. This would require $k^2+k+1-c=0$, impossible for integral $k$.

Next suppose the projective orbit were algebraic on a progression of step $h$. The Zariski closure of the sampled tail over $\C(n)$ would be a finite nonempty set. It is invariant under the $h$-step map because shifting a tail deletes a single point and the transition is invertible away from finitely many base indices. More explicitly, a polynomial relation vanishes eventually on the progression if and only if its shifted pullback does, working in projective charts. Adjoin the first $h-1$ images, shifting the base labels back, to get a finite one-step invariant set.

Each irreducible component of the resulting algebraic cover is preserved by an iterate. On its smooth projective model the induced automorphism covers translation by a positive integer. Its finite branch locus must therefore lie over infinity alone. For a cover of degree $d'$ the total ramification over infinity is at most $d'-1$. Riemann--Hurwitz gives $-2\le-2d'+d'-1$, forcing $d'=1$. All branches are rational.

A cycle of rational branches $R_i$ satisfies $R_{i+1}(n+1)=\Phi_n(R_i(n))$, with cyclic subscripts. Their limits form a periodic orbit of $X\mapsto 2-1/X$, which is conjugate to translation by one via $X\mapsto 1/(X-1)$. All limits are therefore one. If the cycle contains distinct branches, the rational differences $\Delta_i=R_{i+1}-R_i$ satisfy
\[
 \Delta_{i+1}(n+1)=\frac{n^2\Delta_i(n)}{(n+1)^2R_i(n)R_{i+1}(n)}.
\]
They have the same nonzero leading term at infinity, contrary to $\sum_i\Delta_i=0$. A singleton was already excluded. This proves density on each progression and excludes any finite invariant algebraic set for an iterate.

Finally, a linear recurrence for either observable in \eqref{observ} on a progression gives a rational identity among its iterated pullbacks by density. Solving for the last shift shows that the forward pullbacks span a finite-dimensional space over $\C(n)$. The union of their poles is finite since a basis has finitely many poles. It is nonempty by nonconstancy and is invariant since pullback maps the union into itself and preserves its cardinality. This contradicts the preceding paragraph. A progression mixing both parities can be restricted to every other term, since a polynomial recurrence yields a rational companion system whose two-step iterates are linearly dependent in finite dimension. This completes part (1).

\section{Descent from level three}
Let $\alpha=a/b\in\Q$, $b>0$, $|\alpha|<1/2$. Fix a progression of step $H$. For every prime $p\equiv1\pmod{4bH}$ put $l=(p-1)/2$ and take
\[
 b_i=i+(1-p)\alpha,\qquad \eta_{b_i}=(-1)^{i+l},\qquad -l\le i\le l.
\]
These are consecutive integers and include zero since $|(p-1)\alpha|<l$. Both $l$ and $(p-1)\alpha$ are even, so $\chi=1$. The distribution identity follows from
\[
 \sum_{i=-l}^l(-1)^{i+l}e^{b_i t}
 =e^{(1-p)\alpha t}\frac{\cosh(pt/2)}{\cosh(t/2)}.
\]
There are infinitely many such primes. For instance, given a finite list take a large integer $A$ divisible by all listed primes and by $m=4bH$. Each prime divisor of the cyclotomic value $\Phi_m(A)>1$ is prime to $A m$ since $\Phi_m(0)=1$, and $A$ has order $m$ there by separability of $X^m-1$. The moments are $p$-integral since the signed secant numbers $E_i$ defined by $\sech t=\sum E_it^i/i!$ are integers by inversion of $\cosh t$ in exponential series.

\subsection{Entry into level one}
Take $s=3$, $k=1$, so $q=4,r=3,d=1,N=4p-1$. In the coordinate $z=x-\alpha$, the centered $T_3$ vanishes on even powers. Its moments at degrees $3,5,7,9$ are $1,-5/2,175/16,-1281/16$. Its size-four moment matrix has ones on the antidiagonal and zeros above it. Thus $D_4(T_3)=1$ and
\[
 Q=z^4+\tfrac52 z^2-\tfrac{75}{16},\qquad T_3(Q^2)=0,\qquad
 K=T_3(z^5Q)=-41.
\]
In the last evaluation use \eqref{van} and $T_3(Q^2)=0$ to translate $x$ to $z$.

Put $v=4\alpha^2$ and $A=v^3+9v^2+75v+75$. Direct expansion gives
\begin{align*}
 D_3(L_{3,\alpha})&=-5A/32,\\
 D_4(L_{3,\alpha})&=\frac{205}{32}
 \left(A+\frac{(v-5)^3(v+15)^3}{26240}\right).
\end{align*}
For clarity, the entry of index sum $j$ in either determinant is
\[
 \binom{j+3}{3}\sum_{i=0}^j\binom ji\alpha^{j-i}2^{-i}E_i.
\]
Since $D_3\ne0$, the norm $U$ equals $D_4/D_3$ by changing the last monomial to the monic orthogonal polynomial. Hence the outgoing mass is
\begin{equation}\label{initial}
 t_0=U/K-1=\frac{(v-5)^3(v+15)^3}{26240 A},
 \qquad -\frac14<-\frac{1125}{5248}\le t_0<0.
\end{equation}
Indeed $A\ge75$ and $0<(5-v)(15+v)\le75$.

\subsection{Iteration at level one}
Write $M_t=L_{1,\alpha}+t\dd$, $c=3/4+\alpha^2$ and $B=3(1-c)/c$. For $s=k=1$ we have $q=r=2,d=0,N=2p$. Now $D_2(T_1)=-1$, $Q=z^2+3/4$ and $K=1$, by using $T_1(z)=1$, $T_1(z^3)=-3/4$, $T_1(z^5)=25/16$. Again $T_1(Q^2)=0$. Expansion at the upper left entry gives
\[
 D_2(M_t)=-c(1+Bt),\qquad D_3(M_t)=-c(1+Bt+c^2t).
\]
Thus the new mass is
\begin{equation}\label{mob}
 t'=\frac{D_3(M_t)}{D_2(M_t)}-1=\frac{c^2t}{1+Bt}.
\end{equation}
Its nonzero fixed point is $t_*=-c(1+c)/3\le-7/16$. For $t_*<t<0$, one has $1+Bt>c^2>0$ and $t<t'<0$. Starting at \eqref{initial} the masses $t_m$ are distinct and tend to zero. At every step $D_2(M_{t_m})\ne0$. The required unit conditions discard only finitely many primes at that step.

\subsection{Specialization of the transferred relation}
Assume a P-recursive completion on $b_0\bmod H$ at level three. Use \eqref{row} with rational polynomials. The first application of Lemma~\ref{push} moves the class to $b_0-3$ and replaces $P_i(j)$ by $P_i(j-1)$. Each further step subtracts two from the class and leaves these polynomials unchanged. For every $m\ge0$ we obtain
\[
 \sum_{i=0}^l P_i(j-1)a_{j+iH}(M_{t_m})=0,
 \quad j\equiv b_0-3-2m\pmod H,
\]
where $l$ is the recurrence order. This holds for every positive $j$ with a complete row. Each transfer has its own infinite set of good primes.

Take $m$ through multiples of $H$ and fix any positive $j\equiv b_0-3\pmod H$. Every $D_{j+iH}(M_t)$ is affine in $t$ since just one entry changes, and is nonzero at zero by Section~\ref{first}. Thus at most $l+1$ distinct masses have to be excluded for this row. The rational function of $t$ on the left vanishes at infinitely many remaining masses. It is identically zero and is regular at zero. Substitution of zero yields a nontrivial recurrence on a progression at level one, contradicting part (1). This proves Theorem~\ref{main}.

\section{Scope and reproducibility}
The direct level-one proof in Section~\ref{first} specializes the projective argument of \cite{CU}. The classification uses exact identities at two scales. The local calculation needs one prime at a time, while the transfer needs infinitely many primes. In particular the classification does not put the Bernoulli weights within the arithmetic ladder with unit weights. The odd-level condition \eqref{isotropic} is an explicit local hypothesis. Extending the shifted result to other levels requires further control of local determinants and masses.

The optional script \texttt{anc/check.py} uses only the Python standard library to verify the four displayed determinant evaluations and the orthogonality and norm identities for the two local polynomials. Each determinant term of size $r$ has degree at most $r(r-1)\le12$ in $\alpha$ and at most one in the mass, which occurs only in the top left entry. The expanded right sides satisfy the same bounds. Exact evaluation at thirteen distinct shifts and two masses therefore certifies the identities by interpolation.

\section*{Disclosure}
ChatGPT assisted with developing arguments, writing the verification script and drafting this manuscript. This version has not undergone independent external peer review.


\begin{thebibliography}{99}
\bibitem{Gamma} S. Zhanakhmetov, An arithmetic criterion for non-holonomicity and its application to continued fractions for Euler's constant, Hexagon 2612.07335v1.
\end{thebibliography}
\end{document}